\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,microtype}
\usepackage[margin=0.95in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Certified flavor bounds for two heterotic Yukawa textures},pdfauthor={Mingon Kim}}

\title{Certified flavor bounds for two heterotic Yukawa textures}
\author{Mingon Kim\\[-1pt]
  {\small Independent Researcher}\\[-1pt]
  {\small \href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}}}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the coefficient magnitudes required by the two $X_{6770}/\mathbb Z_2$
flavor textures of Constantin, Leung, Lukas and Nutricati. In their displayed
basis, with fixed backgrounds and a lower magnitude limit of $0.1$, we prove
that an upper limit of $5$ separates the benchmarks throughout a box of
fermion masses containing the quoted experimental ranges: model 1 realizes
every unitary CKM matrix with $|V_{tb}|\geq0.999$, whereas model 2 realizes
none. Holding the same texture normalization fixed and using common-$M_Z$
running mass targets makes both benchmarks feasible under that limit.
With the original ceiling of $9$, we enclose the model-2 feasibility boundary
on a two-singlet slice in a strip of width $0.00025$ in one coordinate.
Finally, at nominal masses and fixed backgrounds, a single nonreal coefficient
in either texture suffices to move $|V_{cb}|$ continuously from $0.020$ to
$0.080$ while preserving two other mixing moduli and the signed angle
$\gamma=66.4^\circ$. All three results have independently executable numerical
certificates. They describe fixed-basis effective mass matrices with free
entry coefficients.
\end{abstract}

\section{Which restrictions constrain the fit?}
A successful parameter fit at one point leaves open how much of the agreement
is enforced by the texture. The two three-family examples of
Constantin et al.\ \cite{clln} make this question concrete. Singlet insertions
give a known factor for each entry of a mass matrix. A dimensionless
coefficient multiplies that factor. The published search varied real
coefficients and matched mixing moduli within a prescribed tolerance. The
authors also noted the availability of phases. We allow independent complex
entries subject to explicit bounds and ask for exact target singular values
and mixing invariants. The independent coefficient convention is the
one used for the two displayed examples: contributions to a given entry
share its coefficient, and the charged-lepton and down-quark coefficients
can differ.

A coefficient cap is operationally defined once the weak basis, operator
normalization, background, and mass inputs have been specified. A change of
basis can change which entries vanish or contain phases \cite{branco}.
Studying a single nonreal entry has precedent in other quark mass
textures \cite{occam}. Our statements specify its site in each displayed
heterotic texture and enforce magnitude bounds uniformly along a continuous
family. Independent coefficients are an effective parametrization. The
internal geometry might correlate them. First-principles investigations of
physical Yukawa couplings address such correlations in specific
compactifications \cite{geometric}.

\subsection{Matrices and target data}
Let $M_f=T_f\circ C_f$, where $\circ$ denotes entrywise multiplication,
$f=u,d,e$, and all $T_f$ carry units of GeV. At each nonzero entry we
require $0.1<|C_{f,ij}|<K$. Endpoints of ranges in the tables enclose
quantities computed under these strict inequalities. The two benchmarks
each have eight up, nine down, and nine charged-lepton coefficients. Both
have $T_e=T_d$. The singular values of $M_f$ are the masses, and the
unitary mixing matrix, up to quark rephasings, is $V=L_u^\dagger L_d$, where
$L_f$ is the matrix of left singular vectors in increasing mass order.

For reproducibility, write $p=0.7$ and $h=0.07$. The model-1 scales are
\[
 T_u=48.930\begin{pmatrix}0&1&1\\1&p&p\\1&p&p\end{pmatrix},\qquad
 T_d=166.979\begin{pmatrix}a&b&c\\pa&c&pc\\pa&c&pc\end{pmatrix},
\]
where $a=h^2$, $b=h^3p^2+h^2p$, and $c=pb+ha$.
In model 2 let $x=\langle\phi_{3,5}\rangle$ and
$y=\langle\Phi_2\rangle$. All other moduli are held at their displayed
values. The nominal pair is $(x,y)=(0.5,0.07)$. In the original order,
\[
 T_u=83.764\begin{pmatrix}p^3&p^3&p\\p^3&p^3&p\\p&p&0\end{pmatrix},
 \qquad T_d=152.511\begin{pmatrix}A&A&B\\A&A&B\\B&B&C\end{pmatrix},
\]
\begin{equation}\label{eq:scales2}
 A=0.007y+0.002401x,\qquad B=0.0049x,\qquad C=0.000002058+0.01x .
\end{equation}
Throughout, the displayed decimal inputs specify mathematical targets.
Except for the mass-box analysis, the nine nominal singular values in GeV are
\[
  (0.00216,1.27,172.4),\quad(0.00467,0.093,4.18),\quad
  (0.000511,0.1057,1.77682).
\]
For the background analysis we use the direct-mixing reference~\cite{pdgckm}
\[
(|V_{us}|,|V_{ub}|,|V_{cb}|,\gamma)=(0.22431,0.00389,0.0407,66.4^\circ).
\] Unitarity gives $|V_{tb}|^2=1-|V_{ub}|^2-|V_{cb}|^2$.
The cap and background tests allow all coefficient phases. The final test
restricts complex phases to a single down-sector entry.

\section{Coefficient caps and the choice of input masses}
\label{sec:cap}

At the printed background values, the answer to the cap test depends on the
mass prescription. Table~\ref{tab:cap-input} specifies two Cartesian boxes
of nine target singular values. The first contains the published intervals
in Table II of Ref.~\cite{clln} and the current PDG mass intervals, using
the direct top measurement~\cite{pdgq,pdgl}. It follows the benchmark's
mixed-scale numerical prescription. In particular, the PDG light-quark
masses are at 2 GeV and the charm and bottom masses are quoted at their own
$\overline{\mathrm{MS}}$ masses. The second box contains the full-SM
$M_Z$ entries of Tables II and III of Huang and Zhou~\cite{hz} and the
$M_Z$ Yukawa intervals for the 2024 inputs of Antusch, Hinze and
Saad~\cite{updated}. For both we use the effective mass convention
$m_f=(246\,\mathrm{GeV})y_f/\sqrt 2$, with a common fixed reference vev as in Ref.~\cite{hz}. We apply this convention to the Yukawas tabulated in Ref.~\cite{updated}, whose running Higgs vev is defined separately.
The boxes allow independent choices even where the underlying fits have
correlations. We assign no joint confidence level to either box.

\begin{table}[htbp]
\centering
\begin{tabular}{lcc}
\hline
Target & Mixed benchmark box (GeV) & Common $M_Z$ box (GeV)\\
\hline
$u$   & $[0.00190,0.00265]$ & $[0.00102,0.00144]$\\
$c$   & $[1.25,1.29]$ & $[0.603,0.637]$\\
$t$   & $[172.30,172.90]$ & $[167.51,169.01]$\\
$d$   & $[0.00450,0.00515]$ & $[0.00248,0.00286]$\\
$s$   & $[0.088,0.104]$ & $[0.04855,0.05777]$\\
$b$   & $[4.16,4.21]$ & $[2.813,2.865]$\\
$e$   & $[0.000510,0.000512]$ & $[0.00048262,0.00048352]$\\
$\mu$ & $[0.10560,0.10580]$ & $[0.101743,0.101789]$\\
$\tau$& $[1.77666,1.77710]$ & $[1.72828,1.72891]$\\
\hline
\end{tabular}
\caption{Mass domains of the two certificates. The table includes the
quoted precision of its inputs and small outward enlargements.}
\label{tab:cap-input}
\end{table}

\paragraph{Uniform cap test.}
Fix any unitary quark mixing matrix $V$ with $|V_{tb}|\geq r_0=0.999$.
For every mass tuple in the mixed box, model 1 admits a solution with
$0.112390\leq |c|\leq 4.043367$ in every nonzero entry. Every model-2
solution for those targets requires $K>5.521062$. For every mass tuple
in the common-$M_Z$ box, both models admit solutions. All nonzero
coefficients have magnitudes in $[0.104953,3.782928]$ for model 1 and
$[0.107403,4.240440]$ for model 2. All bounds are rounded outwards.
The CKM domain includes every unitary matrix compatible with the quoted
PDG direct marginal intervals for $|V_{cb}|$ and $|V_{ub}|$ because
$1-0.0420^2-0.00405^2>r_0^2$~\cite{pdgckm}. It also contains the
$M_Z$ CKM interval of Ref.~\cite{updated}. The phase and the mixing
among the two light families can vary freely within this domain.

\paragraph{Model-2 obstruction.}
Use a simultaneous row and column permutation to put the up-sector
texture zero in the first entry. Write $A=M_u$, $B=M_d$, $T_u,T_d$
for the associated mass matrices and positive-entry scales, and
$P=I-e_1e_1^\dagger$. Let $u,b$ be unit left singular vectors for the
top and bottom quarks. The normalized column $x=Ae_1/\|Ae_1\|$ is
orthogonal to $e_1$, and
\[
 |u_1|\leq\|(I-uu^\dagger)x\|
 \leq \frac{m_c}{\|Ae_1\|}
 \leq p_{\max}
 =\frac{\max m_c}{0.1\sqrt{\sum_i(T_u)_{i1}^2}} .
\]
The first inequality follows from
$|u^\dagger x|^2\leq1-|u_1|^2$. The second uses the second singular
value of $A$. Decomposition along and orthogonal to $u$, with
$|u^\dagger b|=|V_{tb}|\geq r_0>p_{\max}$, gives
\[
 \|Pb\|\geq r_0\sqrt{1-p_{\max}^2}
             -p_{\max}\sqrt{1-r_0^2}.
\]
Indeed $|b_1|\leq r a+\sqrt{1-r^2}\sqrt{1-a^2}$ for
$a=|u_1|$, $r=|u^\dagger b|$. The right-hand side increases in $a$
and decreases in $r$ over $a\leq p_{\max}<r_0\leq r$. For a bottom
right singular vector $w$, the inequality
$m_b\|Pb\|=\|PBw\|\leq\|PB\|_F\leq K\|PT_d\|_F$
now yields the stated bound using $\min m_b=4.16$ and $\max m_c=1.29$.

\paragraph{Constructive inclusion.}
In each permuted texture let
$e=(1,0,0)^T$, $f=(0,1,1)^T/\sqrt2$, $g=(0,1,-1)^T/\sqrt2$.
Take $p=0.16$ for mixed-box model 1 and respectively $p=0.082,0.067$
for common-box models 1 and 2. Write $h=\sqrt{1-p^2}$,
$n=\sqrt{(m_t p)^2+(m_c h)^2}$, $q=m_t p/n$ and $z=m_c h/n$. Form
the orthogonal matrices
\[
 U=(g,\ h e-p f,\ p e+h f), \qquad
 S=(g,\ q e+z f,\ -z e+q f).
\]
Then $A=U\,\mathrm{diag}(m_u,m_c,m_t)\,S^\dagger$ has
$A_{11}=0$ exactly. The two other first-row magnitudes are $n/\sqrt2$,
the two other first-column magnitudes are $m_c m_t/(\sqrt2 n)$, and the
remaining four entries are
$[p h(m_t^2-m_c^2)/n\pm m_u]/2$. These expressions give uniform
entrywise coefficient bounds by division by the corresponding $T_u$.

Let $w$ be the normalized second row of the permuted $T_d$, viewed as a
column, except for common-box model 1 where $w=(1,1,1)^T/\sqrt3$.
Choose any unitary $R$ with last column $w$. Take $D$ diagonal and unitary
so that the charm and top terms in the first entry of $UDVe_3$ have
the same argument, with arbitrary phase for a zero term. Set
$B=UDV\,\mathrm{diag}(m_d,m_s,m_b)R^\dagger$. Using $UD,SD$ as the
up singular bases gives precisely the target mixing matrix $V$.
Write $t_i=|U_{i3}|$, $b'=UDVe_3$ and
$\epsilon_i=\sqrt{(1-r_0^2)(1-t_i^2)}$. Cauchy's inequality gives
$r_0t_i-\epsilon_i\leq |b'_i|\leq t_i+\epsilon_i$, with the sharper
lower bound $r_0p$ for the first entry by the phase choice.
For each entry one has
\[
 \bigl|\,|B_{ij}|-m_b |b'_i|w_j\bigr|
 \leq m_s\sqrt{1-w_j^2}.
\]
The two light singular values give the right-hand side by Cauchy's
inequality on their two-dimensional subspace. Finally choose Fourier
left and right charged-lepton bases. Each mass-matrix magnitude lies
between $(m_\tau-m_\mu-m_e)/3$ and $(m_\tau+m_\mu+m_e)/3$.
The supplied integer-arithmetic checker bounds these three expressions
entry by entry and verifies inclusion of the more recent Yukawa ranges.

The cap separates the textures over the first mass prescription and
accepts both over the second. This comparison holds the texture scales
fixed while replacing the target masses. Evolving a particular
compactification to the measurement scale would additionally require
matching, threshold corrections, and the corresponding running
parameters.

\section{Moving two singlet backgrounds in model 2}
\label{bg:section}
Let \(x=\langle\phi_{3,5}\rangle\in[0.1,0.7]\) and
\(y=\langle\Phi_2\rangle\in[0.01,0.07]\). Hold the remaining singlet and
Higgs inputs at their model-2 benchmark values and restore the coefficient
range \(0.1<|c|<9\). This section uses the nine central benchmark masses
and the direct CKM target, including its signed phase. Set $(a,b,c)=(A,B,C)$ as defined in Eq.~\eqref{eq:scales2}, with $v_d=152.511$ GeV and $v_u=83.764$ GeV. Only the down-quark and charged-lepton texture scales vary over this slice.

\paragraph{A uniform bracket.}
Define
\[
 p=\frac{m_c}{0.1\sqrt{2}\,(0.7v_u)},\qquad
 r=\sqrt{1-|V_{ub}|^2-|V_{cb}|^2},\qquad
 \beta=pr+\sqrt{(1-p^2)(1-r^2)} .
\]
Let \(X(y)\) be the unique positive \(x\) solving
\begin{equation}
 4a(x,y)^2+2b(x)^2 =
 \frac{m_b^2(1-\beta^2)}{(9v_d)^2} .
 \label{bg:edge}
\end{equation}
For every \(y\) in the stated range, the full target is impossible when
\(x\leq X(y)\) and attainable when \(x\geq X(y)+0.00025\), within the
stated \(x\) range. Thus the part of the rectangle left unclassified has
at most \(1/2400\) of its area. This fraction uses the coordinate area
\(dx\,dy\); it has no probability interpretation. The argument does
not require the feasibility set to be monotonic within the unresolved strip.
\[
\begin{array}{c|ccc}
 y & 0.01 & 0.04 & 0.07\\ \hline
 X(y)\ \text{(approximately)} & 0.344668320425 & 0.312326104729 & 0.275060346628
\end{array}
\]

\paragraph{Exclusion.}
Let \(t,b_L\) be the left top and bottom singular vectors. The normalized
third up column \(u\) has \(u_3=0\), and the norm of its unnormalized
projection perpendicular to \(t\) is at most \(m_c\). The nonzero
coefficient floor and the two entries \(0.7v_u\) give
\(|t_3|\leq (1-|t^\dagger u|^2)^{1/2}\leq p\).
Since \(|t^\dagger b_L|=r>p\), decomposition along \(t\) gives
\(|(b_L)_3|\leq\beta\). Projecting the down matrix on its first two
rows gives \(m_b\sqrt{1-\beta^2} \leq
\| (M_d)_{1:2,:}\|_F < 9v_d\sqrt{4a^2+2b^2}\).
This proves the exclusion, including equality in~\eqref{bg:edge}.
The left side of~\eqref{bg:edge} is strictly increasing with \(x,y\)
throughout the rectangle; at \(x=0\) it lies below the right side for
every permitted \(y\). Hence \(X(y)\) exists uniquely and decreases with \(y\).

\paragraph{Construction on strips.}
The exact matrices are constructed in singular-value form as
\(M_u=U D_u R_u^\dagger,\ M_d=U V D_d R_d^\dagger,\
M_e=F D_e F^\dagger\), where \(D_f\) lists the corresponding
ascending positive masses, \(V\) is the target CKM matrix, and
\(F_{ij}=\exp(2\pi\mathrm{i}(i-1)(j-1)/3)/\sqrt3\).
To fix \(U,R_u\), write \(e=(1,0,0)^T\),
\(f=(0,1,1)^T/\sqrt2,\ g=(0,1,-1)^T/\sqrt2\).
Take \(p_0=0.1523,\ h=\sqrt{1-p_0^2}\) and let
\((q_0,z_0)=(m_t p_0,m_c h)/\|(m_t p_0,m_c h)\|\).
Writing \(\delta\) for the standard CKM phase, start from the column bases
\[
  (\mathrm{i}e^{\mathrm{i}\delta}g,\;he-p_0 f,\;p_0 e+hf),
 \qquad (g,\;q_0e+z_0 f,\;-z_0e+q_0 f).
\]
Cyclically permuting the rows of each in order \((2,3,1)\) gives
\(U,R_u\) respectively. In the zero entry,
\(m_c hq_0-m_t p_0z_0=0\) exactly.

Divide \(y\) into 1200 equal closed strips \([l,h_y]\). At each lower
edge \(y=l\), select a rational trial coordinate near \(X(l)+0.00016\);
call it \(x_l\). Normalize the second row of \(T_d(x_l,l)\) as a
column, add \((-0.001125,0.001261,0)^T\), then normalize again to get
\(w\). Define \(k=(w\times e)/\|w\times e\|\), \(n=w\times k\),
\(\theta=2.471524\). The columns of \(R_d\) are
\[
 e^{1.166318\mathrm{i}}(k\cos\theta+n\sin\theta),\quad
 e^{-1.982200\mathrm{i}}(-k\sin\theta+n\cos\theta),\quad w .
\]
The mass matrices are fixed throughout that strip. For each nonzero
entry of \(d,e\), the verifier checks
\[
  0.1\,T_{ij}(0.7,0.07)< |(M_f)_{ij}| < 9\,T_{ij}(x_l,l),\qquad
  x_l<X(h_y)+0.00025.
\]
It also checks all eight nonzero up coefficients. By the monotonicity of
the scales, division by the scales at the desired point now gives valid
coefficients throughout the specified region. These are finite
outward-rounded interval tests on explicit witnesses. No numerical fit
or interpolation between computed observables enters the certificate.
The standalone verifier is \texttt{background/verify.py}. A separate
implementation in \texttt{background/audit\_arb.py} corroborates the full
two-dimensional bracket using 200-bit Arb balls, a 1024-strip partition
and integer bisection in place of the quadratic formula.

\begin{figure}[htbp]
\centering
\includegraphics[width=.92\linewidth]{background-map.pdf}
\caption{Model 2 at $K=9$ and nominal mass and mixing targets. Vertical
slices hold $y=\langle\Phi_2\rangle$ fixed. The computed boundary and
the constructive envelope differ by $0.00025$ in
$x=\langle\phi_{3,5}\rangle$, finer than the main panel can resolve.
The right panel shows the endpoints at $y=0.04$ on an expanded scale.
At the marked points ($x=0.30$), the masses alone fit throughout the horizontal
segment. OpenAI Codex wrote the plotting program used to draw these curves
from the computed boundary.}
\label{bg:fig}
\end{figure}

\paragraph{A fixed-\(x\) comparison.}
At \(x=0.30\) the full target is excluded when \(y=0.01\) and is attained
when \(y=0.07\). All nine masses alone are attainable for every \(y\) on this
segment. For the latter claim retain the up and lepton matrices, replace
the down matrix by \(Q D_d Q^T\), and set
\[
 Q=\begin{pmatrix}
 1/\sqrt2&-z/\sqrt2&\sqrt{1-z^2}/\sqrt2\\
 -1/\sqrt2&-z/\sqrt2&\sqrt{1-z^2}/\sqrt2\\
 0&\sqrt{1-z^2}&z
 \end{pmatrix},\qquad z=0.813 .
\]
The coefficient floor and cap hold at the appropriate endpoint scales
by the same interval tests. Thus the additional mixing information
changes the answer even where fitting the masses is possible throughout.

\section{A single nonreal coefficient throughout a continuous CKM interval}
\label{ph:section}

Keep the nine nominal masses and the singlet and Higgs backgrounds of each
printed example fixed. For every \(x\in[0.020,0.080]\), both benchmarks admit
the four simultaneous targets
\[
 |V_{us}|=0.22431,\qquad |V_{ub}|=0.00389,\qquad |V_{cb}|=x,\qquad
 \gamma=\arg[-V_{ud}V_{ub}^{*}/(V_{cd}V_{cb}^{*})]=+66.4^\circ.
\]
The eight nonzero up-sector coefficients and the nine charged-lepton
coefficients in each benchmark are real and fixed throughout the interval.
The sole nonreal down-sector coefficient in the paper's displayed weak
basis occupies entry \((1,1)\) in model 1 and \((3,1)\) in model 2.
All 26 nonzero magnitudes obey \(0.1<|c|<9\).
The down-sector coefficients depend continuously on \(x\).
This interval probes the range of the parametrization and includes values
well outside experimental errors. Counting complex entries depends on the
chosen basis. Other mass textures with one CP-violating phase have been
studied, for example by Tanimoto and Yanagida~\cite{occam}.

\subsection{Real up and charged-lepton matrices}
\label{ph:real}
Write \(D_u,D_d,D_e\) for the positive diagonal mass matrices in ascending
mass order. Put \(z=19/200\), \(k=1/\sqrt{2}\),
\(a=k\sqrt{1-z^2}\), \(b=(1-z)/2\), \(c=(1+z)/2\), and set
\[
 L_0=\begin{pmatrix}a&a&z\\ b&-c&a\\-c&b&a\end{pmatrix},\qquad
 R_0=\begin{pmatrix}0&q&-p\\ k&kp&kq\\-k&kp&kq\end{pmatrix},
 \quad (p,q)=\frac{(m_c a,m_t z)}{\sqrt{(m_c a)^2+(m_t z)^2}} .
\]
Take \(L=L_0,R=R_0\) in model 1 and cyclically reorder the rows of both
matrices to \((2,3,1)\) in model 2. Both factors are orthogonal.
\(M_u=L D_u R^{T}\) has precisely the required structural zero because
\(m_c a q=m_t z p\). The real charged-lepton matrix is \(M_e=O D_e O^T\),
with columns of \(O\) equal to \((1,-1,0)/\sqrt2\),
\((1,1,-2)/\sqrt6\), and \((1,1,1)/\sqrt3\).

\subsection{Construction of the complex entry}
\label{ph:complex}
Use the standard unitary CKM parametrization with positive cosines,
\(s_{13}=|V_{ub}|\), \(s_{12}=|V_{us}|/c_{13}\), and \(s_{23}=x/c_{13}\).
Set \(y=\sin\gamma\,c_{12}s_{23}s_{13}/(s_{12}c_{23})\) and
\[
 e^{i\delta}=e^{i\gamma}\bigl(\sqrt{1-y^2}+iy\bigr).
\]
Indeed the invariant angle is \(\arg(s_{12}c_{23}e^{i\delta}+c_{12}s_{23}s_{13})\).
The displayed branch gives zero imaginary part and positive real part
after multiplication by \(e^{-i\gamma}\). It has \(\sin\delta>0\)
and hence a positive Jarlskog invariant.

Let \(P\) reorder rows to \((2,3,1)\) in model 1 and be the identity in
model 2. With \(V\) the target matrix, define
\[
 S=PL\,{\rm diag}(e^{i\alpha},e^{i\beta},1)V,\qquad
 H=S D_d^2 S^\dagger.
\]
Here \(\beta=0.0016/x\) radians in model 1 and \(\beta=0\) in model 2.
Choose \(\alpha\) so that \({\rm Im}\,H_{12}=0\). To specify the branch,
set \(W=PL\), \(G=V D_d^2 V^\dagger\),
\(B_{pq}=(W_{1p}W_{2q}-W_{1q}W_{2p})G_{pq}\) for \(p<q\), and let
\[
 C={\rm Im}(e^{i\beta}B_{23}),\quad
 g=e^{-i\beta}B_{12}+B_{13},\quad A={\rm Im}\,g,\quad B={\rm Re}\,g,\quad
 r^2=A^2+B^2 .
\]
Then \({\rm Im}\,H_{12}=C+A\cos\alpha+B\sin\alpha\).
For \(\epsilon=+1\) in model 1 and \(-1\) in model 2, take
\[
 e^{i\alpha}=(A+iB)\bigl(-C+i\epsilon\sqrt{r^2-C^2}\bigr)/r^2.
\]
The certificate verifies \(r^2>C^2\) throughout.

Let \(T\) be the lower Cholesky factor of \(H\) with positive diagonal.
The first two rows of \(T\) are real because \(H_{12}\) is real.
Put \((u,v)=({\rm Im}\,T_{31},{\rm Im}\,T_{32})\),
\(n=\sqrt{u^2+v^2}\), \(e=(u,v,0)^T/n\), \(t=(-v,u,0)^T/n\),
and \(w=(0,0,1)^T\). The certificate verifies \(n>0\).
The real orthogonal matrix \(Q\) with columns \(e,(t+w)/\sqrt2,(-t+w)/\sqrt2\)
therefore puts the entire imaginary part of \(TQ\) into entry \((3,1)\),
where it equals \(n\). Set \(M_d=P^T TQ\).
Its masses are the diagonal entries of \(D_d\) because its left Gram matrix
is \(P^T H P\). Its left diagonalizer is \(P^T S\), so the physical CKM
matrix is \(V\) up to unobservable row phases. With all coefficients real,
real singular-value decompositions would instead force the Jarlskog
invariant to vanish, proving that one nonreal entry is minimal here.

\subsection{Certificate of coefficient bounds}
\label{ph:certificate}
We divide every nonzero matrix entry by its printed background-dependent
scale to recover the coefficient. For numerical stability the certificate
uses complementary minors of the unitary \(S\) to compute the small
Cholesky pivots. In particular, if \(m_k\) are the down masses,
\(\widetilde d_k=\prod_{j\ne k}m_j^2\),
\(h=\sqrt{H_{11}}\), and \(l=\sqrt{\sum_k\widetilde d_k |S_{3k}|^2}\),
then \(T_{22}=l/h\),
\(T_{32}=-\sum_k\widetilde d_k S_{3k}\overline{S_{2k}}/(hl)\), and
\(T_{33}=m_1m_2m_3/l\). These identities follow by taking the
Gram determinants of the first two rows and using the cofactor identity
for a unitary matrix.

The verifier uses Arb's outward-rounded real and complex balls at 160-bit
working precision. It evaluates the formulas on 2048 contiguous closed
rational subintervals of \([0.020,0.080]\) for each model. The following
decimal endpoints are rounded outward and enclose every coefficient in
the specified sectors for the constructed family.
\[
\begin{array}{c|cc}
 \text{Model}& |c^{u,e}| \ (17\ \text{entries}) &
 |c^d| \ (9\ \text{entries})\\ \hline
 1 &[0.123,2.503]&[0.233,5.722]\\
 2 &[0.103,2.984]&[0.148,8.436]
\end{array}
\]
The self-contained script \texttt{phase/certify.py} uses
\texttt{basis.py}, \texttt{phase\_family.py}, and
\texttt{python-flint} 0.8.0.
Its output is recorded in \texttt{phase/certificate.json}.

\section{Interpretation}
Three restrictions have different consequences. First, changing the allowed
mass values within their quoted ranges preserves the cap-five separation
under the original benchmark convention. Changing the scale convention
of the targets can erase it. The bottom mass, in particular, enters linearly
in the obstruction. The mixed-scale and common-scale boxes are two numerical
tests of the same texture factors. A physical comparison across scales
requires evolving the Yukawa matrices and matching the effective theories,
including any supersymmetric thresholds and Higgs normalization.

Second, a lower limit on one singlet obtained on a one-dimensional slice
can move appreciably when a second singlet is released. The width
of the uncertified band is a bound in the chosen coordinates, not a
probability or a measure of the abundance of vacua. Third, restricting the
support of the complex phase to one entry does little to localize
$|V_{cb}|$ on the tested interval. Each value has its own down-sector
coefficients. This statement concerns the flexibility of the texture when
three other mixing inputs are given. It does not supply a mass or a mixing
prediction from a stabilized compactification.

\paragraph{Reproducibility.}
The cap proof uses rational inequalities and integer-enclosed radicals.
The background and single-phase constructions use outward-rounded intervals
and balls, respectively \cite{arb}. The Supplemental Material~\cite{supp}
contains the verification programs, numerical certificates and plotting
code. OpenAI Codex (GPT-6.2 Astra) assisted with the proofs and wrote
and ran the verification programs. A separate forward calculation
reconstructs the singular values, mixing moduli and signed angle from
the matrices at 19 sample points.

\paragraph{Data Availability.}
The mass targets, mixing inputs and benchmark definitions are given in
the text and tables. The code and numerical results supporting the
certified bounds are included in the Supplemental Material~\cite{supp}.

\paragraph{Conflicts of Interest.}
The author declares no competing interests.

\paragraph{AI Use Disclosure.}
Mingon Kim posed the questions about coefficient bounds, withheld mixing
observables and background dependence, directed the comparisons, and
requested the extended calculations. OpenAI Codex (GPT-6.2 Astra)
developed the mathematical constructions, wrote and ran the verification
and plotting programs, and drafted the manuscript. The two-singlet
enclosure was checked with separate implementations in mpmath and Arb.
The forward checks used a separate singular-value decomposition.

\end{document}